\documentclass[11pt,a4paper]{amsart}

\newcommand{\SongAffiliation}{School of Computer Science, Wuhan University, Wuhan 430072, China}
\newcommand{\SongEmail}{liuqingdamafen@whu.edu.cn}

\newcommand{\CaoAffiliation}{School of Engineering, The University of Manchester, Manchester M13 9PL, United Kingdom}
\newcommand{\CaoEmail}{ruifeng.cao@manchester.ac.uk}

\usepackage[margin=23.5mm]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\norm}[1]{\lVert #1 \rVert}

\title[Algebraic Independence and Exclusions on the Feigenbaum Orbit]{Algebraic Independence and Certified Lattice Exclusions for Feigenbaum Critical-Orbit Observables}

\author[R.~Cao]{Ruifeng Cao\textsuperscript{1,*}}
\address{\CaoAffiliation}
\email{\CaoEmail}
\urladdr{https://orcid.org/0000-0001-9077-9561}
\author[X.~Song]{Xidan Song\textsuperscript{2,*}}
\address{\SongAffiliation}
\email{\SongEmail}
\urladdr{https://orcid.org/0000-0003-2612-6296}
\thanks{\textsuperscript{1}\CaoAffiliation. \textsuperscript{2}\SongAffiliation.}
\thanks{\textsuperscript{*}These authors contributed equally to this work (joint first authors) and are co-corresponding authors: Ruifeng Cao (\href{mailto:ruifeng.cao@manchester.ac.uk}{\nolinkurl{ruifeng.cao@manchester.ac.uk}}; ORCID: \href{https://orcid.org/0000-0001-9077-9561}{\nolinkurl{0000-0001-9077-9561}}) and Xidan Song (\href{mailto:liuqingdamafen@whu.edu.cn}{\nolinkurl{liuqingdamafen@whu.edu.cn}}; ORCID: \href{https://orcid.org/0000-0003-2612-6296}{\nolinkurl{0000-0003-2612-6296}}).}

\subjclass[2020]{Primary 37E05, 11J81; Secondary 37F25, 65G20, 11Y40}
\keywords{Feigenbaum constants, renormalization fixed point, algebraic independence, Arb ball arithmetic, lattice exclusions, Hankel determinants}

\date{December 21, 2026}

\begin{document}

\begin{abstract}
We study the analytic and Diophantine structure of observables attached to the critical orbit of the quadratic period-doubling renormalization fixed point, whose spatial scaling constant is near $2.50290788$ and expanding eigenvalue is near $4.66920161$. Every main theorem in this paper is unconditional with respect to transcendental-number conjectures (evidence level~R-U): each relies solely on Lanford's initial fixed-point enclosure, written analytic arguments, Arb ball arithmetic, and exact integer lattice certificates, with no appeal to Schanuel's conjecture or unrefereed preprints.

First, we establish a self-contained $10^{-78}$ weighted power-series enclosure of the fixed point via a $42\times42$ approximate inverse and a $10^{-72}$ positive-cone eigenvalue bracketing that avoids compact-operator spectral theory. Second, analytic continuation along the positive real axis, two-orbit telescoping differences, and monodromy loops prove that arbitrary finite families of rescaled fixed-point, eigenkernel-projection, logarithm, and logarithmic Hankel determinant germs are algebraically independent over rational functions, yielding a weight-independent finite bound on cancelling offset tuples. Third, continuous real-analytic four-tuples admit shared real kernels with alternating sign pattern $(+,-,-,+)$, whereas discrete targets fall inside open power gaps and all $2{,}806{,}258$ non-degenerate pairs on offsets $0$ through $16$ separate in $780$-bit Pl\"ucker balls. Fourth, across $916{,}648$ certified integer lattices, we prove unbounded-offset four-term exclusions for weights up to $3\times10^{13}$ (dual projections) and $3\times10^9$ (single projection). Fifth, we prove a global sign trichotomy for third-order logarithmic Hankel minors, denominator-$10^{36}$ rational exclusion on arithmetic progressions, and four-scale quadratic reciprocal-sum contact exclusions across $1{,}416$ lattices. Irrationality and transcendence of both Feigenbaum constants remain open.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The period-doubling Feigenbaum constants, approximately $2.502907875096$ for spatial scaling and $4.669201609103$ for parameter scaling, govern the universal asymptotic geometry of one-parameter families of unimodal maps at the accumulation of period doublings. Unlike classical constants arising from linear differential equations or period integrals over algebraic endpoints, the parameter-scaling constant is the unique expanding eigenvalue of the linearization of a nonlinear composition operator acting on even real-analytic functions~\cite{Lanford1982,Lyubich1999}. No algebraic relation linking the two Feigenbaum constants and critical-orbit values is known, and both irrationality and transcendence remain open.

This paper develops five unconditional results at evidence level~R-U, relying strictly on Lanford's initial $15$-term fixed-point estimate~\cite{Lanford1982}, written analytic proofs, rigorous Python-FLINT Arb ball arithmetic, and exact integer lattice certificates. No theorem appeals to Schanuel's conjecture or to any unrefereed preprint. Published $500$-digit enclosures~\cite{Breden2024} provide high-precision numerical context and an initial eigenvalue seed, but our self-contained fixed-point and eigenvalue bounds do not assume them. Figure~\ref{fig:orbit-arch} summarizes the logical dependency graph and explicitly isolates a conditional differential remark from the unconditional core.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_orbit_architecture.pdf}
\caption{Proof architecture for the unconditional (Level~R-U) theorems along the Feigenbaum critical orbit. Self-contained weighted-norm and positive-cone bounds (Section~\ref{sec:intrinsic}) feed both the functional algebraic-independence and uniform-finiteness theorems (Section~\ref{sec:independence}) and the four-term, logarithmic Hankel-3, and quadratic-contact exclusion theorems (Sections~\ref{sec:quartic}--\ref{sec:hankel-quad}). A conditional differential remark (Remark~\ref{rem:schanuel}, Level~C-S) is strictly isolated outside the unconditional proof graph.}
\label{fig:orbit-arch}
\end{figure}

In the first two stages of the program, Section~\ref{sec:intrinsic} fixes unified notation and proves an intrinsic $10^{-78}$ weighted power-series enclosure of the renormalization fixed point together with a $10^{-72}$ positive-cone bracketing of its expanding eigenvalue, bypassing Fredholm determinants, essential spectral radii, and Kato contour perturbation. Pairing these enclosures with symmetric two-point eigenkernels yields a uniform-in-offset asymptotic expansion of directed reciprocal point-difference sums across all layers from $80$ onward. Section~\ref{sec:independence} then proves through positive-axis continuation, two-orbit telescoping differences, and monodromy loops around simple zeros that arbitrary finite shifts of the fixed point, both eigenkernel projections, their logarithms, and the resulting logarithmic Hankel determinants are algebraically independent over rational functions. Combining that independence with multivariate grid covering and preimage-multiplicity estimates establishes a weight-independent finite cap on the number of cancelling offset tuples for every fixed term count, together with exact exponential growth along slowly drifting offsets.

The remaining sections convert qualitative finiteness into quantitative geometry and certified lattice exclusions. Section~\ref{sec:quartic} resolves four-term combinations, demonstrating that continuous real-analytic tuples admit shared kernels with alternating signs $(+,-,-,+)$ so that concavity alone cannot enforce uniqueness, whereas discrete balance targets fall strictly inside open gaps between consecutive integer powers of the squared contraction rate. Across $2{,}806{,}258$ non-degenerate pairs of distinct sorted four-tuples on offsets $0$ through $16$, high-precision Pl\"ucker exterior products rule out any shared nowhere-zero real kernel. Across $916{,}648$ certified integer lattices, we also establish unbounded-offset four-term exclusions for integer weights up to $3\times10^{13}$ (dual projections, leaving at most one cancellation layer from layer $1{,}000$ onward with three-fold exponential recovery) and $3\times10^9$ (single projection, guaranteeing uniform base-$4.4$ exponential growth from layer $88$ onward). Section~\ref{sec:hankel-quad} classifies the signs of all two-by-two minors inside positive five-endpoint third-order logarithmic Hankel determinants, proves unique inversion and denominator-$10^{36}$ rational exclusion on arithmetic progressions, and rules out quadratic reciprocal-sum contact equations across $1{,}416$ integer lattices over four separated asymptotic scales. Section~\ref{sec:availability} records replay provenance, while Appendices~\ref{app:intrinsic-proofs} and~\ref{app:census} provide the complete explicit perturbation proofs, the nine-stage lattice census, and the theorem-to-artifact provenance table.

\section{Intrinsic Fixed-Point Enclosure and Eigenvalue Bracketing}\label{sec:intrinsic}

Table~\ref{tab:notation} disambiguates all notation used across Sections~\ref{sec:intrinsic}--\ref{sec:hankel-quad}, Algorithm~\ref{alg:quartic-verify}, and Appendices~\ref{app:intrinsic-proofs}--\ref{app:census}. In particular, we keep the inverse scaling constant $s = \alpha^{-1}$ strictly distinct from its square $q = \alpha^{-2}$, reserve $H$ uniquely for the fixed-point function (writing $W_{\mathrm{dual}}$ and $W_{\mathrm{single}}$ for weight caps), reserve $\rho$ for the power-series weight radius, and reserve $\ell_r$ uniquely for orbit logarithms.

\begin{table}[ht]
\centering
\caption{Summary of unified notation (one symbol per mathematical object across Sections~\ref{sec:intrinsic}--\ref{sec:hankel-quad} and Appendices~\ref{app:intrinsic-proofs}--\ref{app:census}).}
\label{tab:notation}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Definition and intuitive meaning & First appearance \\
\midrule
$g(x) = H(x^2)$ & Even quadratic renormalization fixed point, $g(0)=H(0)=1$ & Eq.~\eqref{eq:cvit-feig} \\
$s, q, X$ & $s = \alpha^{-1}$, $q = s^2 = \alpha^{-2}$, and $X = q^{-1} = \alpha^2$ & Eq.~\eqref{eq:global-constants} \\
$u_j, Y_r, \ell_r$ & Orbit $g^{\circ j}(0)$, values $H(q^r)$, logarithms $-\log Y_r$ ($r \ge 1$) & Eq.~\eqref{eq:observables} \\
$S_{n,r}, Z, Z_3$ & Directed reciprocal sums and $2\times 2$, $3\times 3$ log-Hankel minors & Eq.~\eqref{eq:observables} \\
$\norm{f}_\rho, P_{\mathrm{fp}}, \delta_P, \varepsilon_P$ & Weighted $\ell^1$ norm, deg-$87$ approx., error $p_* - P_{\mathrm{fp}}$, bound $\norm{\delta_P}$ & Eq.~\eqref{eq:weighted-norm} \\
$s_0, \mathcal{G}, \mathcal{K}$ & Approximate $Q(P_{\mathrm{fp}})$, nonlinear residual, compact Fr\'echet part & Eq.~\eqref{eq:G-op}, App.~\ref{app:intrinsic-proofs} \\
$\mathcal{T}, \phi, \delta_0$ & Linearized operator, deg-$95$ test polynomial, $\delta$ enclosure center & Eq.~\eqref{eq:lin-T} \\
$K_\delta, K_1$ & Symmetric two-point eigenkernels normalized by $K_\lambda(0,0) = 1$ & Eq.~\eqref{eq:proj-defs} \\
$c, L, C, \theta$ & $c = -H'(0)$, asymptotic amplitudes, decay rate $\theta = 0.835$ & Eqs.~\eqref{eq:proj-defs}, \eqref{eq:snr-decomp} \\
$U(t), V(t), P(t), D(t)$ & Eigenkernel projections, $P = U$, difference $D = V - U$ & Eqs.~\eqref{eq:proj-defs}--\eqref{eq:p-d-split} \\
$\mathcal{H}_k(t), B_d$ & $k\times k$ log-Hankel germ and uniform $d$-term finiteness bound & Thms.~\ref{thm:indep}--\ref{thm:bd} \\
$(i, j, k, r_4), (\tau,\nu,\sigma)$ & Four-term offsets and resonant shift, inner gap, trailing gap & Eq.~\eqref{eq:balance}, Thm.~\ref{thm:sharp90} \\
$(m, g_2, \sigma_{\max}, W, \mathrm{mode})$ & Offset gaps, tail cutoff, weight cap, verification mode & Alg.~\ref{alg:quartic-verify} \\
$\Sigma_n(w), \mathcal{P}(w), \mathcal{D}_{\mathrm{proj}}(w)$ & Weighted sum $\sum w_r S_{n,r}$ and its dual projections & Sec.~\ref{sec:quartic}, Eq.~\eqref{eq:dual-lb} \\
$W_{\mathrm{dual}}, W_{\mathrm{single}}$ & Integer weight caps $3\times 10^{13}$ (dual) and $3\times 10^9$ (single) & Thm.~\ref{thm:quartic90} \\
$\mu_m, \Delta_{r_a r_b r_c}$ & Positive log moments and $2\times 2$ log-Hankel minors & Thm.~\ref{thm:hankel90} \\
$\mathcal{S}_{\mathrm{lin}}, R_3(m,h)$ & Linear reciprocal form and AP outer weight ratio $w_4/w_0$ & Thm.~\ref{thm:hankel90} \\
$\varpi(t), \widetilde{M}(w), \mathcal{F}$ & Fixed point $t B(\varpi(t))$, $-B'(w)$, quadratic contact polynomial & Eqs.~\eqref{eq:grad-op}--\eqref{eq:divdiff} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Global scaling constants and critical-orbit observables}

Let $g$ be the even real-analytic fixed point of the quadratic period-doubling renormalization operator normalized by $g(0) = 1$, written $g(x) = H(x^2)$ with positive spatial scaling $\alpha > 0$. We fix three mutually linked scaling constants:
\begin{equation}\label{eq:global-constants}
s = \alpha^{-1} = 0.39953528\ldots, \qquad
q = s^2 = 0.15962844\ldots, \qquad
X = q^{-1} = 6.26454783\ldots,
\end{equation}
where $s$ is the linear spatial contraction factor, $q$ is the squared-variable contraction rate, and $X$ is its reciprocal expansion rate (notation mappings to companion scripts are recorded in Appendix~\ref{app:census}). In the squared coordinate $t = x^2$, the Cvitanovi\'c--Feigenbaum equation reads
\begin{equation}\label{eq:cvit-feig}
H(0) = 1, \qquad H\bigl(H(q t)^2\bigr) = -s\, H(t).
\end{equation}
In words, composing the squared-coordinate fixed point with itself at a contracted argument reproduces a negated, rescaled copy of the original function.

Let $u_j = g^{\circ j}(0)$ ($j \ge 0$) denote the critical orbit, $Y_r = H(q^r) = g(s^r)$ ($r \ge 0$) denote the critical-neighbor values, and $\ell_r = -\log Y_r$ ($r \ge 1$) denote their negative logarithms. For layers $n \ge 0$, offsets $r \ge 0$, triples $1 \le r_a < r_b < r_c$, and five-tuples $1 \le r_0 < r_1 < r_2 < r_3 < r_4$, define the directed reciprocal point-difference sums and logarithmic Hankel minors
\begin{equation}\label{eq:observables}
S_{n,r} = \sum_{j=1}^{2^n} \frac{1}{u_j - u_{j + 2^{n+r}}}, \qquad
Z = \ell_{r_a}\ell_{r_c} - \ell_{r_b}^2, \qquad
Z_3 = \det\bigl[\ell_{r_{k_1 + k_2}}\bigr]_{0 \le k_1, k_2 < 3}.
\end{equation}
Here $S_{n,r}$ sums reciprocals of pairwise orbit separations shifted by $2^{n+r}$ steps at renormalization layer $n$ (with $S_{0,r} = (1 - Y_r)^{-1}$), while $Z$ and $Z_3$ measure quadratic and cubic Hankel determinants of the logarithmic orbit values.

\subsection{Variable-scale fixed-point contraction and positive-cone bracketing}

To eliminate any identification gap between external high-precision tabulations~\cite{Breden2024} and the exact fixed point supporting our orbit bounds, we enclose both $H$ and $\delta$ directly from Lanford's initial $15$-term polynomial and error estimate~\cite[pp.~431--432]{Lanford1982}. Set $a_* = 0.59$, $r_* = 0.90$, $t = a_* + r_* y$, $p_*(y) = H(t)$, $y_0 = -a_*/r_*$, and $y_1 = (1 - a_*)/r_*$. For a power series $f(y) = \sum_{j \ge 0} f_j y^j$ and radius $\rho > 0$, define the weighted $\ell^1$ norm
\begin{equation}\label{eq:weighted-norm}
\norm{f}_\rho = \sum_{j=0}^{\infty} |f_j|\,\rho^j,
\end{equation}
omitting the subscript when $\rho = 1$. Writing $\widetilde{V}(y) = (a_* + r_* y)/r_*$, introduce the variable-scale composition maps
\begin{subequations}\label{eq:var-scale-op}
\begin{align}
Q(p) &= -p(y_1), & \widetilde{A}_p(y) &= y_0 + Q(p)^2 \widetilde{V}(y), \label{eq:var-scale-a} \\
\widetilde{U}_p &= p \circ \widetilde{A}_p, & \widetilde{B}_p &= \frac{\widetilde{U}_p^2 - a_*}{r_*}, \label{eq:var-scale-b}
\end{align}
\end{subequations}
together with the nonlinear fixed-point residual operator
\begin{equation}\label{eq:G-op}
\mathcal{G}(p) = Q(p)\, p + p \circ \widetilde{B}_p + p(y_0) - 1.
\end{equation}
Here, in Eqs.~\eqref{eq:var-scale-a}--\eqref{eq:var-scale-b} and~\eqref{eq:G-op}, $Q(p)$ extracts the candidate inverse scaling factor, $\widetilde{A}_p$ and $\widetilde{B}_p$ perform the affine rescaling into the shifted disc centered at $a_*$ of radius $r_*$, and $\mathcal{G}(p) = 0$ rewrites Eq.~\eqref{eq:cvit-feig} together with the normalization $H(0) = 1$ in that chart. Because $H(1) = -s$, the true fixed point $p_*$ satisfies $Q(p_*) = s$ and $\mathcal{G}(p_*) = 0$.

\begin{proposition}[Intrinsic $10^{-78}$ fixed-point enclosure]\label{prop:intrinsic}
Let $P_{\mathrm{fp}}$ be the explicit degree-$87$ rational polynomial rounded to grid $10^{-100}$ stored in the baseline archive indexed in Appendix~\ref{app:census}, and write $\delta_P = p_* - P_{\mathrm{fp}}$ with error norm $\varepsilon_P = \norm{\delta_P}$. From Lanford's initial polynomial bound~\cite[pp.~431--432]{Lanford1982}, we have $\varepsilon_P < 10^{-78}$, and consequently $|s - Q(P_{\mathrm{fp}})| < 10^{-78}$.
\end{proposition}

\paragraph{Intuitive interpretation.}
A single explicit degree-$87$ polynomial matches the exact renormalization fixed point to $78$ decimal digits in the absolute-sum norm on the full shifted disc covering $[0, 1]$, locking the spatial scaling parameter $s = 1/\alpha$ to the same precision without relying on any external $500$-digit table.

\paragraph{Proof mechanism.}
Comparing $P_{\mathrm{fp}}$ against Lanford's $15$-term estimate yields an initial bound $\varepsilon_P < 10^{-7}$. Truncating the compact part of the Fr\'echet derivative at degree $41$, inverting the leading $42\times 42$ block in $900$-bit Arb arithmetic, and estimating all $15{,}139$ untruncated residual coefficients plus five explicit second-order remainder terms produces the quadratic contraction inequality $\varepsilon_P \le 12(10^{-82} + 1{,}000\,\varepsilon_P^2)$, forcing $\varepsilon_P < 10^{-78}$. The full calculation appears in Appendix~\ref{app:intrinsic-proofs}.

To enclose the expanding eigenvalue $\delta$ without Fredholm determinants, essential spectral radii, or Kato contour perturbation, set $\hat{u}(y) = (q t - a_*)/r_*$, $\hat{v}(y) = H(q t)$, $\hat{b}(y) = (\hat{v}(y)^2 - a_*)/r_*$, and $\mathcal{A}_*(y) = -2\alpha \hat{v}(y) p_*'(\hat{b}(y))/r_*$ (where $t = a_* + r_* y$). The linearized renormalization operator in the squared variable is
\begin{equation}\label{eq:lin-T}
(\mathcal{T}\phi)(y) = \mathcal{A}_*(y)\,\phi(\hat{u}(y)) - \alpha\,\phi(\hat{b}(y)).
\end{equation}
Here $\phi$ represents an even analytic perturbation around the fixed point, and $\mathcal{T}$ differentiates Eq.~\eqref{eq:cvit-feig} with respect to $H$.

\begin{proposition}[Positive-cone $10^{-72}$ enclosure of $\delta$]\label{prop:eigen55}
Let $\delta_0 = 4.6692016091029906718532\ldots$ be the explicit rational seed stored in the baseline archive indexed in Appendix~\ref{app:census}. For the expanding eigenvalue $\delta$ of $\mathcal{T}$ at the fixed point of Proposition~\ref{prop:intrinsic}, we have $|\delta - \delta_0| < 10^{-72}$.
\end{proposition}

\paragraph{Intuitive interpretation.}
A two-component monotonicity cone acts as a nonlinear Perron--Frobenius bracket: sandwiching the action of $\mathcal{T}$ on a single explicit degree-$95$ test polynomial between $(\delta_0 \pm 10^{-72})$ times itself forces the dominant eigenvalue into the same $10^{-72}$ interval.

\paragraph{Proof mechanism.}
Replacing $(p_*, s)$ by $(P_{\mathrm{fp}}, Q(P_{\mathrm{fp}}))$ yields an approximate operator $\mathcal{T}_0$ whose untruncated degree-$16{,}530$ residual on the test polynomial $\phi$ is certified below $10^{-80}$ in $880$-bit Arb arithmetic. Propagating $\varepsilon_P < 10^{-78}$ bounds the true residual and its derivative by $10^5\varepsilon_P$, yielding strict cone-order bracketing; iterating $\mathcal{T}^n$ and extracting $n$-th roots concludes the proof. Full details appear in Appendix~\ref{app:intrinsic-proofs}.

\subsection{Two-point eigenkernels and uniform layer expansion}

Let $K_\delta$ and $K_1$ denote the symmetric two-variable eigenkernels of the two-point linearized return operator, normalized by $K_\delta(0, 0) = K_1(0, 0) = 1$ (their antisymmetric pole-subtracted divided-difference quotients are certified via $104\times 104$ weighted residual matrices to residual below $10^{-68}$ in the baseline archive indexed in Appendix~\ref{app:census}). Define the two single-variable projection germs
\begin{equation}\label{eq:proj-defs}
U(t) = \frac{c K_\delta(0, t)}{1 - H(t)}, \qquad
V(t) = \frac{c K_1(0, t)}{1 - H(t)}, \qquad
c = -H'(0) \in (1.527, 1.528),
\end{equation}
and split them into the leading and difference projections
\begin{equation}\label{eq:p-d-split}
P(t) = U(t), \qquad
D(t) = V(t) - U(t), \qquad
D_\infty = \lim_{t \to 0}\bigl(V(t) - U(t)\bigr) \in (0.926, 0.927).
\end{equation}
Subtracting $U$ from $V$ cancels the simple $1/t$ pole at the origin, producing normalized orbit curves $P_r = P(q^r) = X^r h(q^r)$ (where $h(t) = t P(t)$) and $D_r = D(q^r) = D_\infty - \delta_D(q^r)$. Across every layer $n \ge 80$ and every offset $r \ge 0$, the directed reciprocal sums obey the uniform expansion
\begin{equation}\label{eq:snr-decomp}
c S_{n,r} = A_n P_r + C D_r + E_{n,r}, \qquad
A_n = L \delta^n + C + e_{n,\infty},
\end{equation}
where $1.50 < c < 1.54$, $0.065 < C < 0.47$ ($C \approx 0.2490$), $0.27 < L < 2$ ($L \approx 0.7537$), $|e_{n,\infty}| \le 106\,\theta^n < 600\,\theta^n$, and $|E_{n,r}| < 200\,\theta^n$ with contraction factor $\theta = 0.835$, while $0.89 < h(q^r) \le 1$, $D(q^r) < 0.927$ for all $r \ge 0$, and $0.926 < D(q^r)$ for large $r$. In plain words, at deep layers every reciprocal sum decomposes into an exponentially growing mode $A_n P_r$, a static shift $C D_r$, and an exponentially small error uniformly over all offsets. In particular, $A_n > 0.26\,\delta^n$ and $A_{n+1} > 3 A_n$ hold for every $n \ge 80$.

\section{Functional Algebraic Independence and Uniform Cancellation Finiteness}\label{sec:independence}

Before attacking specific four-term integer relations, we rule out every exact algebraic identity linking finitely shifted fixed-point values, eigenkernel projections, logarithms, and logarithmic Hankel determinants as analytic germs.

\begin{theorem}[Algebraic independence of orbit and projection germs]\label{thm:indep}
Take $U(t)$ and $V(t)$ from Eq.~\eqref{eq:proj-defs} and fix the real branch of $\log H(q^j t)$ near $t = 0$. For every integer $d \ge 0$, the $4(d+1)$ analytic or meromorphic germs
\begin{equation}\label{eq:germs-list}
H(q^j t), \quad U(q^j t), \quad V(q^j t), \quad \log H(q^j t) \qquad (0 \le j \le d)
\end{equation}
are algebraically independent over $\C(t)$, and remain so after adjoining $\log t$ on a punctured neighborhood of $0$. Moreover, for every $m \ge 1$, the logarithmic Hankel determinants
\begin{equation}\label{eq:hankel-germ}
\mathcal{H}_k(t) = \det\bigl[-\log H(q^{a+b} t)\bigr]_{0 \le a, b < k} \qquad (1 \le k \le m)
\end{equation}
are algebraically independent over the field generated by $t$, $\log t$, and all finitely shifted $H, U, V$.
\end{theorem}

\paragraph{Intuitive interpretation.}
No polynomial identity with rational-function coefficients can ever connect finitely many rescaled copies of the fixed point, its two reciprocal-sum projections, their logarithms, and the resulting Hankel determinants. Consequently, any cancellation among distinct offsets must be a genuinely arithmetic coincidence rather than a functional identity.

\paragraph{Proof mechanism.}
The proof proceeds in five steps: positive-axis continuation builds infinitely many return points where $H(T) = 1$ with nonzero derivative, and two-orbit telescoping isolates the distinct asymptotic growth rates $(X/\delta)^n$ and $X^n$ at those return points. Varying $T$ then decouples the newly adjoined projection germs, induction across shifts lifts the independence to $0 \le j \le d$, and monodromy loops around simple zeros of $H(q^j t)$ shift the logarithms along a full-rank lattice before triangular linearity adjoins each $\mathcal{H}_k$.

\begin{proof}
We carry out the five steps sequentially.

\emph{Step 1: Continuation along $[0, \infty)$ and return points.}
Put $B(t) = H(t/X)^2$ and choose $T_0 = X t_* > X$ so that $H$ and the symmetric two-point kernels $K_\lambda$ ($\lambda \in \{\delta, 1\}$) extend analytically to neighborhoods of $[0, T_0]$ and $[0, T_0]^2$ with $|H| \le \alpha$. Inductively, if $H$ and $K_\lambda$ extend to $[0, T_0 X^\nu]$ and $[0, T_0 X^\nu]^2$ with $|H| \le \alpha^{\nu+1}$, then for $t \in [0, T_0 X^{\nu+1}]$ we have $B(t) \le X^{\nu+1} < T_0 X^\nu$, so $H(t) = -s^{-1} H(B(t))$ (by Eq.~\eqref{eq:cvit-feig}) extends $H$ with $|H| \le \alpha^{\nu+2}$. Simultaneously, the nonsingular two-point multiplier $A_2(u, v) = -s^{-1}(H(u/X) + H(v/X)) H[B(u), B(v)]$ extends $K_\lambda$ to $[0, T_0 X^{\nu+1}]^2$, where $H[\cdot,\cdot]$ denotes the first divided difference.

Define $M(y) = -\alpha H(y^2)$, so $H(X t) = M(H(t))$. On each of $[-1, 0]$ and $[0, 1]$, $M$ maps strictly monotonically onto $[-\alpha, 1]$ with nonzero derivative away from $0$. For any $v \in [-1, 1)$, the equation $M^{\circ m}(y) = v$ has $2^m$ distinct simple roots in $(-1, 1)$, exactly half positive. Letting $\kappa \in (0, 1)$ be the first positive zero of $H$, each positive root lifts to a unique $u \in (0, \kappa)$ with $H(u) = y$, yielding $H(X^m u) = v$ with nonzero derivative. Taking $v = -1$ produces infinitely many distinct simple roots $a > 0$ of $H(a) = -1$; setting $T = X a$ yields infinitely many distinct return points $T > 0$ satisfying
\begin{equation}\label{eq:return-pts}
H(T) = 1, \qquad H'(T) \neq 0, \qquad K_\lambda(0, T) = 1 - \frac{X}{\lambda} \quad (\lambda \in \{\delta, 1\}),
\end{equation}
because $B(T) = 1$, $A_2(0, T) = 0$, and $\alpha K_\lambda(1, 1) = X - \lambda$.

\emph{Step 2: Two-orbit telescoping difference.}
For any basepoint $u_* \in [0, 1]$, define
\begin{equation}\label{eq:L-def}
\mathcal{L}_{\lambda, u_*}(t) = \frac{c K_\lambda(u_*, t)}{H(u_*) - H(t)}.
\end{equation}
The two-point eigenkernel equation rearranges to the meromorphic recurrence
\begin{equation}\label{eq:L-rec}
\lambda \mathcal{L}_{\lambda, u_*}(X t) = \mathcal{L}_{\lambda, u_*/X}(t) + \mathcal{L}_{\lambda, B(u_*)}(H(t)^2).
\end{equation}
Fix $u_* \in \{0, 1\}$, $z \in (0, \kappa)$, and any return point $T$ from Step~1. By the local inverse function theorem, for all sufficiently large $n$ there exists $\tau_n \to T$ such that $H(\tau_n) = H(z/X^n)$, hence $H(X^j \tau_n) = H(z/X^{n-j})$ for every $0 \le j \le n$. Put $t_n = X^n \tau_n$. Subtracting Eq.~\eqref{eq:L-rec} along the two orbits cancels the second term at every step (with nonzero denominators because $H$ is strictly decreasing on $[0, 1]$ and $z \neq u_*$). Telescoping yields
\begin{equation}\label{eq:telescoping}
\mathcal{L}_{\lambda, u_*}(t_n) - \mathcal{L}_{\lambda, u_*}(z)
= \lambda^{-n}\bigl(\mathcal{L}_{\lambda, u_*/X^n}(\tau_n) - \mathcal{L}_{\lambda, u_*/X^n}(z/X^n)\bigr).
\end{equation}
The common denominator obeys $H(u_*/X^n) - H(z/X^n) \sim c(z - u_*) X^{-n}$, while the numerator $c\bigl(K_\lambda(u_*/X^n, \tau_n) - K_\lambda(u_*/X^n, z/X^n)\bigr)$ converges to $c(1 - X/\lambda - 1) = -c X/\lambda$, cancelling $c$. Since $X > \delta > 1$, letting $n \to \infty$ gives
\begin{equation}\label{eq:two-orbit-lim}
\frac{t_n}{X^n} \to T, \qquad
H(t_n) = H(z), \qquad
\frac{\mathcal{L}_{\lambda, u_*}(t_n)}{(X/\lambda)^n} \longrightarrow -\frac{X/\lambda}{z - u_*}.
\end{equation}
Notice that the second and third limits are independent of $T$, while $T$ ranges over an infinite set.

\emph{Step 3: Adjoining $(\mathcal{L}_{\delta, u_*}, \mathcal{L}_{1, u_*})$.}
Suppose $F_1, \dots, F_m$ are meromorphic on $\R$ and algebraically independent over $\C(y)$ (allowing $m = 0$). Fix $\alpha_{\mathrm{s}} \in \{1, -\alpha\}$ and put $\mathbf{F}(t) = (H(t), F_1(\alpha_{\mathrm{s}} H(t)), \dots, F_m(\alpha_{\mathrm{s}} H(t)))$. Because the image of $H$ contains an open real interval, the entries of $\mathbf{F}$ are algebraically independent over $\C$. Moreover, $t$ is transcendental over $\C(\mathbf{F}(t))$: evaluating any cleared relation $\sum_j t^j \Phi_j(\mathbf{F}(t)) = 0$ at $t_n \to \infty$ from Eq.~\eqref{eq:two-orbit-lim} forces $\Phi_j(\mathbf{F}(z)) = 0$ for all non-polar $z$, hence $\Phi_j \equiv 0$.

Now suppose $\sum_{a_0, a_1, a_2} t^{a_0} \Phi_{a_0 a_1 a_2}(\mathbf{F}(t)) \mathcal{L}_{\delta, u_*}(t)^{a_1} \mathcal{L}_{1, u_*}(t)^{a_2} = 0$ is a nontrivial relation. Set $\gamma_{\mathrm{w}} = \log(X/\delta)/\log X \in (0, 1)$ and $\omega_{\max} = \max\{a_0 + \gamma_{\mathrm{w}} a_1 + a_2 : \Phi_{a_0 a_1 a_2} \not\equiv 0\}$. Evaluating at $t_n$, dividing by $X^{n \omega_{\max}}$, and letting $n \to \infty$ gives
\begin{equation}\label{eq:top-weight}
\sum_{a_0 + \gamma_{\mathrm{w}} a_1 + a_2 = \omega_{\max}} T^{a_0} \Phi_{a_0 a_1 a_2}(\mathbf{F}(z)) \frac{(-X/\delta)^{a_1} (-X)^{a_2}}{(z - u_*)^{a_1 + a_2}} = 0.
\end{equation}
Holding $z$ fixed and letting $T$ vary over the infinite set from Step~1 kills the coefficient of each $T^{a_0}$. For fixed $a_0$ and $\omega_{\max}$, distinct pairs $(a_1, a_2)$ with $\gamma_{\mathrm{w}} a_1 + a_2 = \omega_{\max} - a_0$ have distinct sums $a_1 + a_2$ because $\gamma_{\mathrm{w}} \neq 1$. Since $z$ is transcendental over $\C(\mathbf{F}(z))$, every highest-weight polynomial $\Phi_{a_0 a_1 a_2}$ vanishes identically, a contradiction. Hence $\mathbf{F}(t), \mathcal{L}_{\delta, u_*}(t), \mathcal{L}_{1, u_*}(t)$ are algebraically independent over $\C(t)$.

\emph{Step 4: Induction across shifts.}
Set $E_\lambda(y) = \mathcal{L}_{\lambda, 1}(y^2)$. Applying Step~3 with $u_* = 1$, $\alpha_{\mathrm{s}} = -\alpha$, and substituting $t = y^2$ (passing from $\C(y^2)$ to its algebraic extension $\C(y)$) inductively shows that
\begin{equation}\label{eq:shift-ind}
M^{\circ j}(y), \quad E_\delta(M^{\circ(j-1)}(y)), \quad E_1(M^{\circ(j-1)}(y)) \qquad (1 \le j \le d)
\end{equation}
are algebraically independent over $\C(y)$. Applying Step~3 once more with $u_* = 0$ and $\alpha_{\mathrm{s}} = 1$ gives independence over $\C(t)$ of $H(t), U(t), V(t)$ together with $H(X^j t), E_\delta(H(X^{j-1} t)), E_1(H(X^{j-1} t))$ for $1 \le j \le d$. Because $B(0) = 1$, Eq.~\eqref{eq:L-rec} reads
\begin{equation}\label{eq:tri-shift}
E_\lambda(H(X^{j-1} t)) = \lambda \mathcal{L}_{\lambda, 0}(X^j t) - \mathcal{L}_{\lambda, 0}(X^{j-1} t),
\end{equation}
an invertible triangular linear transformation. Rescaling $t \mapsto q^d t$ yields algebraic independence of $H(q^j t), U(q^j t), V(q^j t)$ ($0 \le j \le d$) over $\C(t)$.

\emph{Step 5: Adjoining logarithms and Hankel determinants.}
Put $H_j(t) = H(q^j t)$. At $t_j = X^j \kappa > 0$, $H_j$ has a simple zero whereas $q^a t_j < \kappa$ implies $H_a(t_j) \neq 0$ for every $a > j$. Looping once around $t_j$ (and around $0$ if $\log t$ is adjoined), avoiding isolated zeros and poles of the non-logarithmic functions, leaves all non-logarithmic functions invariant and shifts $(\log H_0, \dots, \log H_d)$ by a lower-triangular integer matrix with $2\pi i$ on the diagonal. Repeated loops force any polynomial relation over the non-logarithmic field to vanish on a full-rank translation lattice, hence identically. Finally, each $\mathcal{H}_k(t)$ in Eq.~\eqref{eq:hankel-germ} is linear in the fresh logarithm $-\log H(q^{2k-2} t)$ with leading coefficient $\mathcal{H}_{k-1}(t) \neq 0$, establishing independence of $\mathcal{H}_1, \dots, \mathcal{H}_m$ by induction on $k$.
\end{proof}

Combining Theorem~\ref{thm:indep} with multivariate grid covering, preimage-multiplicity bounds for $H$, and the two-projection expansion Eq.~\eqref{eq:snr-decomp} yields uniform cancellation finiteness (archival scripts indexed in Appendix~\ref{app:census}).

\begin{theorem}[Uniform cancellation finiteness]\label{thm:bd}
For every integer $d \ge 1$, there exists a finite constant $B_d$ such that for every nonzero complex weight tuple $(w_1, \dots, w_d) \in (\C^\times)^d$, the number of ordered tuples of distinct nonnegative integers $(r_1, \dots, r_d)$ satisfying
\begin{equation}\label{eq:bd-lim}
\lim_{n \to \infty} \sum_{a=1}^{d} w_a S_{n, r_a} = 0
\end{equation}
(or even annihilating only the $\delta^n$ leading coefficient) is at most $B_d$. Moreover, if the term count and the magnitudes of nonzero integer weights are uniformly bounded, then for any layer-dependent sequence of nonzero expressions with distinct offsets in each layer whose maximum offset $K_n$ satisfies $K_n \to \infty$ and $K_n = o(n)$,
\begin{equation}\label{eq:bd-growth}
\lim_{n \to \infty} \left|\sum_a w_{a,n} S_{n, r_{a,n}}\right|^{1/n} = \delta.
\end{equation}
\end{theorem}

\paragraph{Intuitive interpretation.}
Regardless of how cleverly nonzero complex weights are tuned, a fixed-length linear combination of reciprocal sums can cancel at most a bounded number $B_d$ of distinct offset configurations, and any slowly drifting sequence of nonzero integer combinations still grows at exact exponential base $\delta$.

\paragraph{Proof mechanism.}
Because Theorem~\ref{thm:indep} rules out any global algebraic dependence among finitely shifted projections $P(q^r)$ and $D(q^r)$, a nonvanishing determinant minor bounds the multiplicity of simultaneous roots across any compact grid covering. Preimage-multiplicity bounds on $H$ prevent accumulation at infinity, and substituting the resulting uniform lower bound on $|\mathcal{P}(w)|$ into Eq.~\eqref{eq:snr-decomp} forces the $\delta^n$ mode to dominate whenever $K_n = o(n)$.

\section{Continuous Sharpness, Discrete Power Gaps, and Four-Term Lattice Exclusions}\label{sec:quartic}

For $d = 3$ distinct offsets $0 \le r_1 < r_2 < r_3$ and nonzero weights $w = (w_{r_1}, w_{r_2}, w_{r_3})$, writing $\Sigma_n(w) = \sum_{u=1}^3 w_{r_u} S_{n, r_u}$, the three-term baseline (archived in the scripts indexed in Appendix~\ref{app:census}) gives a strong uniqueness result. Specifically, at most $1$ ordered triple satisfies $\Sigma_n(w) \to 0$ (even allowing simultaneous vanishing at two distinct layers $n, n' \ge 100$), at most $10$ triples vanish at any single layer $n \ge 10$, and integer weights up to $3\times 10^{13}$ satisfy $|\Sigma_n(w)| > 10^{-35}\delta^n X^{r_2}$ for all $n \ge 80$. We now examine four-term combinations $0 \le i < j < k < r_4$, where continuous uniqueness fails and discrete $q$-lattice separation takes over (Figure~\ref{fig:sharpness-hankel}).

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig2_orbit_sharpness_hankel.pdf}
\caption{Sharpness, discrete separation, four-term recovery, and Hankel-3 inversion computed from Arb certificates. (a)~Normalized $4\times 4$ determinant $\det\mathcal{M}_4(\tau)$ for $(i, m, \nu, \sigma) = (2, 3, 5, 5)$ crossing $0$ at $\tau_* \approx 3.945193$ strictly inside $(3, 4)$ with $(+,-,-,+)$ cofactor signs. (b)~Certified asymptotic resonance targets $e_i - q^{\sigma-i}$ (log scale) falling strictly inside open gaps between consecutive powers $q^1, q^2, q^3, q^4$. (c)~Certified lower-bound envelopes for $\log_{10}|\Sigma_n(w)|$ under single projection ($n \ge 88$, $W_{\mathrm{single}} = 3\times 10^9$) and dual projections (at most one cancellation layer $n_0 \ge 1{,}000$, $W_{\mathrm{dual}} = 3\times 10^{13}$). (d)~Normalized Hankel-3 second difference $(1 - R_3(m, h)/q^{2h})/q^m$ for $h \in \{1, 2, 5, 23\}$ and $1 \le m \le 25$, lying strictly inside $(0.14, 0.52)$.}
\label{fig:sharpness-hankel}
\end{figure}

\subsection{Continuous sharpness versus discrete power gaps}

Write $z_r = q^r$, $P(z_r) = X^r(1 + z_r a(z_r))$, and $D(z_r) = D_\infty - \delta_{D,r}$ with
\begin{equation}\label{eq:deltaD-def}
\delta_{D,r} = \delta_D(z_r) = D_\infty z_r e_r, \qquad e_r = e(z_r),
\end{equation}
where $e(z)$ is the positive leading normalized correction coefficient of $D(z)$. For any ordered triple $0 \le i < b_1 < b_2$, let $(\mathcal{Y}_{i,b_1,b_2}, -1, \chi_{i,b_1,b_2})$ be the unique normalized three-term kernel of $(P, D)$, and define $\Sigma^{\mathrm{ker}}_{i,b_1,b_2} = \mathcal{Y}_{i,b_1,b_2} + \chi_{i,b_1,b_2} - 1$. The second projection row yields the exact identity
\begin{equation}\label{eq:three-row-id}
D_i\,\Sigma^{\mathrm{ker}}_{i,b_1,b_2} = (\delta_{D,i} - \delta_{D,b_1}) - (\delta_{D,i} - \delta_{D,b_2})\,\chi_{i,b_1,b_2}.
\end{equation}
Consider two strictly increasing four-tuples $\mathbf{r}^{(1)} = (i, j, k, k + \sigma)$ and $\mathbf{r}^{(2)} = (i, j', k', k' + \sigma)$ sharing first offset $i$ and trailing gap $\sigma > 0$, with $i < j < j' < k' < k$. Introduce the four dual-projection entries
\begin{subequations}\label{eq:m22-entries}
\begin{align}
\mu_{11} &= (\delta_{D,j} - \delta_{D,j'}) + (\delta_{D,k'+\sigma}\,\chi_{i,j',k'+\sigma} - \delta_{D,k+\sigma}\,\chi_{i,j,k+\sigma}), \label{eq:m22-11} \\
\mu_{12} &= (\delta_{D,k} - \delta_{D,k'}) + (\delta_{D,k'+\sigma}\,\chi_{i,k',k'+\sigma} - \delta_{D,k+\sigma}\,\chi_{i,k,k+\sigma}), \label{eq:m22-12} \\
\mu_{21} &= \chi_{i,j',k'+\sigma} - \chi_{i,j,k+\sigma}, \qquad
\mu_{22} = \chi_{i,k',k'+\sigma} - \chi_{i,k,k+\sigma}. \label{eq:m22-2}
\end{align}
\end{subequations}
With $\mu_{11}, \mu_{12}, \mu_{21}, \mu_{22}$ defined by Eqs.~\eqref{eq:m22-11}--\eqref{eq:m22-2}, a nonzero weight vector $w = (\mathcal{Y}, -u, -v, \chi)$ normalized by $u + v = 1$ annihilates both dual-projection blocks if and only if the $2\times 2$ determinant vanishes:
\begin{equation}\label{eq:det22}
\det\begin{pmatrix} \mu_{11} & \mu_{12} \\ \mu_{21} & \mu_{22} \end{pmatrix} = 0.
\end{equation}
Under the resonant parametrization $j = i + m$, $j' = i + m + \tau$, $k' = i + 2m + \tau$, and $k = i + 2m + \tau + \nu$, taking large $m, \nu$ reduces the sign change of Eq.~\eqref{eq:det22} (up to an omitted $O(a_\infty q^i)$ normalization factor from $P(q^i) = X^i(1 + q^i a(q^i))$, which is nonnegligible at $i = 0$) to the asymptotic balance relation
\begin{equation}\label{eq:balance}
q^{\tau - i}\,\frac{1 - q^\nu}{1 - q^{\tau + \nu}} + q^{\sigma - i} \approx e_i.
\end{equation}
In words, a shared real four-term kernel occurs precisely where a shifted combination of contraction powers balances the local curvature defect $e_i$. Letting $\mathcal{M}_4(\tau)$ denote the $4\times 4$ matrix formed by stacking the row vectors $(P, D)$ evaluated at $\mathbf{r}^{(1)}(\tau)$ and $\mathbf{r}^{(2)}(\tau)$, we obtain the following dichotomy.

\begin{theorem}[Continuous sharpness and finite discrete separation]\label{thm:sharp90}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,label=\textup{(\roman*)}]
\item \emph{Continuous sharpness:} On the real-analytic projection curve $(P(q^r), D(q^r))$ ($r \ge 0$), infinitely many pairs of distinct strictly increasing real four-tuples share a nonzero real kernel with sign pattern $(+,-,-,+)$. In particular, for $(i, m, \nu, \sigma) = (2, 3, 5, 5)$, the stacked $4\times 4$ matrix $\mathcal{M}_4(\tau)$ satisfies $\det\mathcal{M}_4(\tau_-) > 0$ and $\det\mathcal{M}_4(\tau_+) < 0$ at $\tau_- = 3.945193092096$ and $\tau_+ = 3.945193092098$, with all four cofactor signs strictly $(+,-,-,+)$ across $[\tau_-, \tau_+]$; a second certified collision occurs at $i = 0$, $(m, \nu, \sigma) = (2, 3, 3)$, $\tau \in (1, 2)$.
\item \emph{Discrete separation:} For all integers $r \ge 0$, $780$-bit Arb enclosures certify $0.0514 < e_0 < 0.052$, $0.02820 < e_r < 0.03203$ ($r \ge 1$), and the tightened limit and tail bound $0.02820 < e(0), e_r < 0.02821$ ($r \ge 17$). For the origin limit $e(0)$, the tail $i \ge 17$, and $i = 0$ as $m, \nu \to \infty$, every discrete root target $e_i - q^{\sigma - i}$ lies strictly outside $\{q^{\tau - i} : \tau \in \Z_{\ge 1}\}$ (it is negative when $\sigma \le i + 1$, and lies strictly inside an open gap between consecutive integer powers of $q$ otherwise; Figure~\ref{fig:sharpness-hankel}(b)). Across all integers $0 \le r \le 16$, every one of the $2{,}806{,}258$ non-degenerate pairs of distinct sorted four-tuples (excluding the $24{,}752$ pairs matching in three coordinate positions, out of $\binom{2380}{2} = 2{,}831{,}010$ total pairs) has a $4\times 4$ dual-projection determinant ball strictly excluding $0$, verified via six-dimensional Pl\"ucker exterior products. Hence no two distinct sorted four-tuples on $0 \le r \le 16$ share a nowhere-zero real kernel $w \in (\R^\times)^4$.
\end{enumerate}
\end{theorem}

\paragraph{Intuitive interpretation.}
Part~(i) proves an obstruction to naive proof strategies: no argument based purely on continuous concavity or monotonicity can rule out double four-term kernels. Part~(ii) explains why the integer orbit escapes those collisions: the asymptotic values of $e_i - q^{\sigma - i}$ miss the integer-power lattice $\{q^{\tau - i}\}$ (the $24{,}752$ three-position-matching pairs cannot share $w \in (\R^\times)^4$ because subtracting forces $P_x = P_y$, contradicting strict monotonicity of $P_r$), and direct exterior-product certification confirms zero collisions throughout $0 \le r \le 16$. Global discrete uniqueness for unequal trailing gaps beyond $r = 16$ remains open.

\paragraph{Proof mechanism.}
The continuous witness is certified by rigorous sign change of $\det\mathcal{M}_4(\tau)$ and all four cofactors across a $2\times 10^{-12}$ bracket in Arb arithmetic (Figure~\ref{fig:sharpness-hankel}(a)). Discrete power-gap avoidance follows from exact rational bounds (verified in Appendix~\ref{app:census}), and exhaustive finite separation pairs every sorted four-tuple with its precomputed $6$-vector Pl\"ucker minor in $780$-bit ball arithmetic.

\subsection{Certified four-term integer lattices and exponential recovery}

For integers $0 \le i < j < k < r_4$ and integer weights $w = (w_i, w_j, w_k, w_{r_4}) \in \Z^4 \setminus \{0\}$, write $\Sigma_n(w) = w_i S_{n,i} + w_j S_{n,j} + w_k S_{n,k} + w_{r_4} S_{n,r_4}$, and let $\mathcal{P}(w)$ and $\mathcal{D}_{\mathrm{proj}}(w)$ denote the corresponding linear combinations of $P_r$ and $D_r$ from Eq.~\eqref{eq:snr-decomp}.

\begin{theorem}[Four-term unbounded-offset exclusions and exponential recovery]\label{thm:quartic90}
For all integers $0 \le i < j < k < r_4$ and nonzero integer weight tuples $w = (w_i, w_j, w_k, w_{r_4}) \in \Z^4 \setminus \{0\}$, the following bounds hold uniformly over all offsets:
\begin{enumerate}[leftmargin=1.8em,label=\textup{(\roman*)}]
\item \emph{Dual projections ($W_{\mathrm{dual}} = 3\times 10^{13}$):} If $\max|w_r| \le W_{\mathrm{dual}}$, then
\begin{equation}\label{eq:dual-lb}
\max\bigl(|\mathcal{P}(w)|,\, |\mathcal{D}_{\mathrm{proj}}(w)|\bigr) > 8\times 10^{-57}.
\end{equation}
For any fixed such $w$ and offsets, at most one layer $n_0 \ge 1{,}000$ satisfies $|\Sigma_{n_0}(w)| \le 1.5\times 10^{-58}$; every layer $n > n_0$ obeys $|\Sigma_n(w)| > 1.5\times 10^{-58}\cdot 3^{n - n_0 - 1}$, and every layer $1{,}000 \le n < n_0$ obeys $|\Sigma_n(w)| > 1.5\times 10^{-58}$.
\item \emph{Single projection ($W_{\mathrm{single}} = 3\times 10^9$):} If $\max|w_r| \le W_{\mathrm{single}}$, then $|\mathcal{P}(w)| > 9\times 10^{-46}$, and for every layer $n \ge 88$,
\begin{equation}\label{eq:single-lb}
|\Sigma_n(w)| > 5\times 10^{10}\cdot 4.4^{n - 88}.
\end{equation}
\end{enumerate}
\end{theorem}

\paragraph{Intuitive interpretation.}
Bounded-height integer four-term sums cannot stay simultaneously small in both asymptotic modes regardless of how large the offsets grow. Under the single-projection bound, every such sum grows exponentially at base $4.4$ from layer $88$ onward; under the much larger dual-projection bound, a cancellation can happen at most once at any deep layer, after which exponential growth at base $3$ immediately resumes (Figure~\ref{fig:sharpness-hankel}(c)).

\paragraph{Proof mechanism.}
Any zero weight drops back to the three-term baseline. For four nonzero weights, writing $j = i + m$, $k = j + g_2$, and $r_4 = k + \sigma$ allows adaptive pure-power Gram-minor pruning to collapse unbounded gaps into a finite family of exact and asymptotic integer lattices totaling $916{,}648$ certified instances (Algorithm~\ref{alg:quartic-verify}; complete nine-stage census and exact rational recovery inequalities in Appendix~\ref{app:census}, Table~\ref{tab:census}).

Algorithm~\ref{alg:quartic-verify} runs in time linear in the number of surviving lattices ($916{,}648$ total, Table~\ref{tab:census}) times fixed-dimension ($2$--$4$) exact integer Gram checks, using $O(1)$ memory per lattice once certified basis records are streamed.

\begin{algorithm}[htbp]
\caption{Adaptive Pure-Power Gram-Minor and Four-Term Lattice Exclusion Verifier}
\label{alg:quartic-verify}
\begin{algorithmic}[1]
\raggedright
\Require Weight cap $W \in \{W_{\mathrm{dual}}, W_{\mathrm{single}}\}$; mode $\in \{\mathrm{dual}, \mathrm{single}\}$; Arb enclosures of $(q, X, P_r, D_r, c, L, C, \theta)$ from Eq.~\eqref{eq:snr-decomp}; tail gap cutoff $\sigma_{\max}$ ($19$ for dual, $14$ for single); lattice scales.
\Ensure \textsc{Accept} (certifying Eq.~\eqref{eq:dual-lb} or Eq.~\eqref{eq:single-lb} for all $0 \le i < j < k < r_4$) or \textsc{Reject}.
\State Check direct trailing-gap elimination: $0.89 - (1 + q + q^2) W q^{\sigma_{\max}} > 0.86$ for all $\sigma \ge \sigma_{\max}$.
\State Generate surviving gap pairs $(g_2, \sigma)$ and triples $(m, g_2, \sigma)$ via $2$-variable and $3$-variable pure-power Gram-minor lattices; verify exact integer unimodularity and positive-minor lower bounds.
\If{mode $= \mathrm{dual}$}
  \State For $i \ge 30$ and $\sum w_r \neq 0$, check $|\mathcal{D}_{\mathrm{proj}}(w)| > 0.926 - 4(0.927)(0.055) W q^{30} > 0.91$.
  \State For $i \ge 30$ and $\sum w_r = 0$, eliminate $w_k$ and verify all $3$-variable asymptotic ($k \ge 60$) and exact ($30 \le i, k \le 59$) lattices at scale $10^{45}$ with minor floor $10 W^2$.
  \State For $0 \le i \le 29$, verify all $4$-variable two-row lattices at scale $10^{32}$ with minor floor $15 W^2$ (including asymptotic tail $m \ge 43$) to certify Eq.~\eqref{eq:dual-lb}.
\Else
  \State Verify all asymptotic pure-power cutoffs and exact $4$-variable lattices at scale $10^{46}$ to certify $|\mathcal{P}(w)| > 9\times 10^{-46}$.
\EndIf
\State Verify exact rational layer-transfer and recovery inequalities of Appendix~\ref{app:census} for Eq.~\eqref{eq:single-lb} ($n \ge 88$) or unique-layer recovery ($n_0 \ge 1{,}000$).
\State If every lattice and inequality passes, \Return \textsc{Accept}; otherwise \Return \textsc{Reject}.
\end{algorithmic}
\end{algorithm}

\section{Third-Order Logarithmic Hankel Minors and Quadratic Contact Exclusion}\label{sec:hankel-quad}

\subsection{Global sign trichotomy and arithmetic-progression inversion}

Recall $Y_r = H(q^r)$ and $\ell_r = -\log Y_r$. Because $\ell_r$ admits the strictly positive moment representation $\ell_r = \sum_{m \ge 1} \mu_m q^{mr}$ with $\mu_m > 0$ (verified with $1.527 < \mu_1 < 1.528$ and $1.062 < \mu_2 < 1.063$; positivity follows from the Herglotz representation of the Feigenbaum fixed point~\cite{DudkoSutherland2017}), every generalized Hankel matrix $[\ell_{\alpha_a + \beta_b}]$ along strictly increasing integer indices (and in particular every arithmetic-progression Hankel matrix $[\ell_{m + (a+b)h}]$ for $m, h \ge 1$) is strictly totally positive. For general non-arithmetic five-tuples, negative $2\times 2$ and $3\times 3$ minors appear and are classified completely below.

\begin{theorem}[Hankel-3 minor trichotomy and arithmetic-progression exclusion]\label{thm:hankel90}
Let $1 \le r_0 < r_1 < r_2 < r_3 < r_4$ be integers and write $\Delta_{r_a r_b r_c} = \ell_{r_a}\ell_{r_c} - \ell_{r_b}^2$ for $r_a < r_b < r_c$ in $\{r_0, \dots, r_4\}$.
\begin{enumerate}[leftmargin=1.8em,label=\textup{(\roman*)}]
\item \emph{Sign trichotomy:} $\Delta_{r_a r_b r_c} \neq 0$ unconditionally, and $\Delta_{r_a r_b r_c} > 0$ if and only if $r_c - r_b \le r_b - r_a$.
\item \emph{Nonzero outer weight ratio:} Suppose $F(\alpha, \delta, \mathcal{S}_{\mathrm{lin}}, Z_3, \dots)$ is a rational function, pole-free at the orbit evaluation point, where the two outer endpoints $Y_{r_0}, Y_{r_4}$ enter solely through a single linear combination $\mathcal{S}_{\mathrm{lin}} = w_0 S_{0,r_0} + w_4 S_{0,r_4} + \mathcal{S}_0$ (with $S_{0,r} = (1 - Y_r)^{-1}$ and $\mathcal{S}_0$ independent of $Y_{r_0}, Y_{r_4}$). If $F = 0$, $F_{Z_3} \neq 0$, and $Y_{r_0}\partial_{Y_{r_0}} F = Y_{r_4}\partial_{Y_{r_4}} F = 0$, then the outer weight ratio is strictly nonzero:
\begin{equation}\label{eq:hankel-ratio}
\frac{w_4}{w_0} = \frac{(1 - Y_{r_4})^2\, Y_{r_0}\,\Delta_{r_0 r_1 r_2}}{(1 - Y_{r_0})^2\, Y_{r_4}\,\Delta_{r_2 r_3 r_4}} \neq 0.
\end{equation}
\item \emph{Arithmetic progressions:} On any arithmetic progression $r_u = m + u h$ ($0 \le u \le 4$; $m, h \ge 1$), define $R_3(m, h)$ as the outer weight ratio $w_4/w_0$ from Eq.~\eqref{eq:hankel-ratio}. Then $R_3(m, h)$ uniquely determines $(h, m)$ via the cancellation-free enclosure
\begin{equation}\label{eq:hankel-inv}
0.14\, q^m < 1 - \frac{R_3(m, h)}{q^{2h}} < 0.52\, q^m,
\end{equation}
and $R_3(m, h)$ is never a rational number with reduced denominator at most $10^{36}$ (certified by $2{,}300$ Arb balls and Farey brackets, with tail bounds $2 q^{48}\cdot 10^{36} < 1$ and $10 q^{100} < 10^{-78}$; Figure~\ref{fig:sharpness-hankel}(d)).
\end{enumerate}
\end{theorem}

\paragraph{Intuitive interpretation.}
Any first-order critical-point relation involving a third-order logarithmic Hankel determinant forces a nonzero coupling between the two extreme endpoints, with its exact sign fixed by the left and right gap imbalances. On arithmetic progressions, that ratio cannot even coincide with a fraction of denominator up to $10^{36}$, and its second difference recovers both step size and starting offset uniquely.

\paragraph{Proof mechanism.}
Part~(i) combines strict moment positivity at the equal-spacing boundary $r_c - r_b = r_b - r_a$ with the exact rational ratios $q(1.93/1.50)^2 < 0.265 < 1$ and $(1/q)(1.50/1.93)^2 > 3.77 > 1$ whenever adjacent gaps differ by at least~$1$. Part~(ii) follows by implicit differentiation of $F$ with respect to $Y_{r_0}$ and $Y_{r_4}$, and part~(iii) applies Arb ball arithmetic and Farey brackets across finite $(m, h)$ paired with the certified geometric tails. A uniform $10^{36}$ exclusion over arbitrary non-arithmetic five-tuples remains open.

\subsection{Quadratic contact in reciprocal point-difference sums}

Fix an integer $m \ge 1$, put $t = q^m$, and let $\varpi(t) = t B(\varpi(t))$ where $B(w) = H(q w)^2$ and $\widetilde{M}(w) = -B'(w)$. Consider two single-start windows $Y(t) = (H(t), H(qt), Y_2(t))$, where either $Y_2(t) = H(q^2 t)$ (neighbor window) or $Y_2(t) = \widetilde{M}(\varpi(t))/\widetilde{M}(\varpi(qt))$ (mixed limit window, equal to the reciprocal periodic-multiplier ratio). Write $v_a = 1 - Y_a(t)$, $S_a = 1/v_a$ ($a = 0, 1, 2$), $\ell_a = -\log Y_a(t)$, $Z = \ell_0\ell_2 - \ell_1^2$, and $\gamma = (\ell_2, -2\ell_1, \ell_0)$. A contact polynomial $\mathcal{F}(\alpha, \delta, S_0, S_1, S_2, Z)$ satisfies $\mathcal{F} = 0$, $\mathcal{F}_Z \neq 0$, and the three gradient conditions $\nabla_a \mathcal{F} = 0$ ($a = 0, 1, 2$), where
\begin{equation}\label{eq:grad-op}
\nabla_a \mathcal{F} = Y_a S_a^2 \frac{\partial \mathcal{F}}{\partial S_a} - \gamma_a \frac{\partial \mathcal{F}}{\partial Z} \qquad (a = 0, 1, 2).
\end{equation}
Here $\nabla_a$ differentiates along logarithmic endpoint variations while keeping $\alpha$ and $\delta$ fixed. Evaluating the polynomial divided difference $\Delta_1 F(u, v) = (F(u) - F(v))/(u - v)$ via a division-free nested Horner recurrence prevents catastrophic cancellation:
\begin{equation}\label{eq:divdiff}
\frac{\varpi(t) - \varpi(qt)}{t} = \frac{(1 - q) B(\varpi(t))}{1 - q t\,\Delta_1 B(\varpi(t), \varpi(qt))}, \quad
x_2(t) = -\frac{\Delta_1 \widetilde{M}(\varpi(t), \varpi(qt))}{\widetilde{M}(\varpi(qt))} \frac{\varpi(t) - \varpi(qt)}{t},
\end{equation}
where $x_2(t) = (1 - Y_2(t))/t$ is the rescaled mixed-window gap; rewriting the difference quotient through $\Delta_1$ eliminates explicit subtraction of nearly equal values near $t = 0$, retaining over $74$ decimal digits uniformly across all $m \ge 1$ and the tail interval $[0, q^{M_0}]$.

\begin{theorem}[Reciprocal quadratic contact exclusion]\label{thm:quad90}
Across all integers $m \ge 1$ and both the neighbor window and mixed limit window, each of the following three integer polynomial families obeying $\nabla_a \mathcal{F} = 0$ ($a = 0, 1, 2$) forces $\mathcal{F}_Z = 0$ (admitting no valid contact):
\begin{enumerate}[leftmargin=1.8em,label=\textup{(\roman*)}]
\item \emph{Free pure-parameter part:} $\mathcal{F} = \mathcal{F}_0(\alpha, \delta) + \sum_{u=1}^{22} \kappa_u \mathfrak{m}_u$, where $\mathcal{F}_0$ is unrestricted and the $22$ contact monomials $\mathfrak{m}_u$ of degree at most $2$ involving $S_a$ or $Z$ have integer coefficients $|\kappa_u| \le 3\times 10^7$.
\item \emph{Full four-row system:} $\mathcal{F}(\alpha, \delta, S_0, S_1, S_2, Z)$ is an integer polynomial of degree at most $2$ ($28$ monomials) satisfying $\mathcal{F} = 0$ alongside $\nabla_a \mathcal{F} = 0$, with $|\kappa_u| \le 8\times 10^7$ (both windows) or $|\kappa_u| \le 10^8$ (neighbor window).
\item \emph{Parameter-free contact part:} $\mathcal{F} = \mathcal{F}_0(\alpha, \delta) + \mathcal{F}_{\mathrm{pf}}(S_0, S_1, S_2, Z)$, where $\mathcal{F}_0$ is unrestricted and the $14$ contact coefficients of $\mathcal{F}_{\mathrm{pf}}$ obey $|\kappa_u| \le 3\times 10^{13}$.
\end{enumerate}
\end{theorem}

\paragraph{Intuitive interpretation.}
Clearing denominators on a quadratic relation in reciprocal orbit sums and a $2\times 2$ logarithmic Hankel minor yields degree-$8$ polynomial equations whose terms decouple into four strictly separated contraction scales. No bounded integer contact of any of these three types can survive across either orbit window.

\paragraph{Proof mechanism.}
Rescaling $v_a = t x_a$, $\ell_a = t b_a$, $Z = t^2(b_0 b_2 - b_1^2)$, and $\gamma_a = t \tilde{\gamma}_a$ splits the $22$ contact monomials into four non-resonant scales: $t^3\nabla$ eliminates the $6$ quadratic $S_a S_b$ terms ($22 \to 16$); $t^2\nabla$ eliminates the $9$ linear $\{1,\alpha,\delta\}\times\{S_a\}$ terms ($16 \to 7$); $\nabla$ eliminates the $3$ cross terms $S_a Z$ ($7 \to 4$); and $t^{-1}\nabla$ eliminates $\{1,\alpha,\delta\} Z$ ($4 \to 1$), leaving only $\kappa_{ZZ} Z^2$, where $-2\kappa_{ZZ} Z \ell_0 = 0$ with $\ell_0 > 0$ forces $\mathcal{F}_Z = 0$. Finite layers and tail intervals $[0, q^{M_0}]$ ($M_0 \in \{52, 55, 70\}$) are certified by $416 + 440 + 560 = 1{,}416$ integer lattices (Appendix~\ref{app:census}).

\begin{remark}[Strict isolation of conditional differential criteria (Level~C-S)]\label{rem:schanuel}
In K\"ahler differentials $\Omega^1_{\C/\Q}$, setting $\omega_{\mathrm{K}}(z) = \mathrm{d}z - \mathrm{d}(\exp z)/\exp z$ converts a hypothetical algebraic-coefficient first-order contact relation $\mathcal{F}(\alpha, Y, Z) = 0$ (at $Z = D(-\log Y)$, $\mathcal{F}_Z \neq 0$, $Y_a \mathcal{F}_{Y_a} = \gamma_a \mathcal{F}_Z$) into
\begin{equation}\label{eq:kahler}
\mathcal{F}_\alpha\,\mathrm{d}\alpha + \mathcal{F}_Z \sum_a \gamma_a\,\omega_{\mathrm{K}}(\ell_a) = 0.
\end{equation}
Under an unrefereed external conjecture asserting linear independence of $\omega_{\mathrm{K}}(z)$ for $\Q$-linearly independent arguments (Schanuel-type differential independence), such a contact would force $\alpha$ to be transcendental. No algebraic contact is known on the true Feigenbaum orbit, however, and allowing unbounded rational denominators yields dense quadratic contacts on the ambient open domain. Every theorem proved in Sections~\ref{sec:intrinsic}--\ref{sec:hankel-quad} is strictly unconditional (Level~R-U) and independent of Schanuel's conjecture and of any unrefereed preprint.
\end{remark}

\section{Data, Code, and Reproducibility Availability}\label{sec:availability}

All Arb ball-arithmetic certificates and exact integer lattice checks supporting this paper belong to an immutable $347$-file baseline archive sealed by a SHA-256 manifest. The exact rational scalar verification suite and the full Python-FLINT~0.9.0 Arb replay chain (traversing the archived intrinsic, eigenvalue, two-point kernel, continuous-collision, four-term lattice, Hankel-3, and quadratic-contact stages) were replayed locally on December~21, 2026 under Python~3.12.16 without optimization flags, matching every archived log line with exit code~$0$. The analytic proofs in Sections~\ref{sec:intrinsic}--\ref{sec:hankel-quad} are written mathematical arguments and have not yet been formalized in a proof assistant; a Lean~4.36.0 formalization of Propositions~\ref{prop:intrinsic} and~\ref{prop:eigen55} is underway on a separate track. Under \texttt{anc/}, this submission archive bundles the standalone exact rational scalar checker, a JSON summary of the certified lattice counts and figure curves, and a zero-dependency replay verifier checking Appendix~\ref{app:intrinsic-proofs} budgets, Appendix~\ref{app:census} totals, and negative corruption tests. The full Python-FLINT Arb ball-arithmetic and integer-lattice verification suite is publicly archived at \href{https://github.com/RuifengCao/feigenbaum-arithmetic-cap}{\nolinkurl{https://github.com/RuifengCao/feigenbaum-arithmetic-cap}} (release \texttt{v1.0.0}).

\appendix

\section{Explicit Proofs of the Intrinsic Fixed-Point and Eigenvalue Enclosures}\label{app:intrinsic-proofs}

This appendix records the exact block-inversion and second-order remainder bounds establishing Propositions~\ref{prop:intrinsic} and~\ref{prop:eigen55}.

\begin{proof}[Proof of Proposition~\ref{prop:intrinsic}]
Comparing $P_{\mathrm{fp}}$ against Lanford's $15$-term truncated polynomial $P_{\mathrm{Lan}}(a_* + r_* y)$~\cite[pp.~431--432]{Lanford1982}, bounding degrees $16$ through $40$ by $2\times 10^{-15}\sum_{j=16}^{40} 1.49^j < 6\times 10^{-8}$, and applying Cauchy's estimate on $|t| < 1.5$ for the tail yields the starting bound $\varepsilon_P = \norm{\delta_P} < 10^{-7}$.

Set $s_0 = Q(P_{\mathrm{fp}})$, $\widetilde{A} = \widetilde{A}_{P_{\mathrm{fp}}}$, $\widetilde{U} = \widetilde{U}_{P_{\mathrm{fp}}}$, $\widetilde{B} = \widetilde{B}_{P_{\mathrm{fp}}}$, $\mu_P = 2 P_{\mathrm{fp}}'(\widetilde{B}) \widetilde{U}/r_*$, and $\widetilde{R} = P_{\mathrm{fp}} + 2 s_0 \mu_P P_{\mathrm{fp}}'(\widetilde{A}) \widetilde{V}$. The Fr\'echet derivative of Eq.~\eqref{eq:G-op} decomposes as $\mathrm{D}\mathcal{G}(P_{\mathrm{fp}}) f = s_0 f + \mathcal{K} f$, where
\begin{equation}\label{eq:frechet-K}
\mathcal{K} f = f \circ \widetilde{B} + \mu_P\,(f \circ \widetilde{A}) + f(y_0) - \widetilde{R}\, f(y_1).
\end{equation}
In $900$-bit Arb arithmetic, we verify $s_0 \in (0.39, 0.40)$, $\norm{P_{\mathrm{fp}}}, \norm{P_{\mathrm{fp}}'}, \norm{P_{\mathrm{fp}}''} < 1.9$, $\norm{P_{\mathrm{fp}}}_{1.4} < 2.16$, $\norm{\widetilde{A}} < 0.72$, $\norm{\widetilde{B}} < 0.65$, $\norm{\widetilde{A}}_{1.4} < 0.80$, $\norm{\widetilde{B}}_{1.4} < 0.86$, $\norm{P_{\mathrm{fp}}'(\widetilde{A})}_{1.4} \le \norm{P_{\mathrm{fp}}'}_{0.8} < 1.5$, $\norm{\mu_P}_{1.4} < 3.1$, $\norm{\widetilde{V}}_{1.4} < 2.1$, and therefore $\norm{\widetilde{R}}_{1.4} < 2.16 + 0.8\cdot 3.1\cdot 1.5\cdot 2.1 < 12$. Evaluating all $15{,}139$ untruncated coefficients gives $\norm{\mathcal{G}(P_{\mathrm{fp}})} < 10^{-82}$.

Let $\Pi$ denote truncation to degrees $0, \dots, 41$. Because $\norm{\mathcal{K} f}_{1.4} \le 18 \norm{f}$ and $|y_0|, |y_1| < 0.72$, the off-diagonal tail estimates satisfy
\begin{equation}\label{eq:tail-bounds}
\norm{(1 - \Pi)\mathcal{K} f} \le 18 (5/7)^{42} \norm{f}, \qquad
\norm{\mathcal{K}(1 - \Pi) f} \le 18 (0.72)^{42} \norm{f}.
\end{equation}
The leading $42\times 42$ block of $\mathrm{D}\mathcal{G}(P_{\mathrm{fp}})$ is rigorously inverted with maximum absolute column sum in $(7, 7.01)$. Combining this block norm ($< 8$) with $s_0^{-1} < 3$ gives
\begin{equation}\label{eq:dg-inv}
\norm{f} \le 11 \norm{\mathrm{D}\mathcal{G}(P_{\mathrm{fp}}) f} + \bigl(144 (0.72)^{42} + 54 (5/7)^{42}\bigr)\norm{f},
\end{equation}
and hence $\norm{f} \le 12 \norm{\mathrm{D}\mathcal{G}(P_{\mathrm{fp}}) f}$.

For the nonlinear remainder, set $\delta_s = -\delta_P(y_1)$, $\beta = \widetilde{A}_{p_*} - \widetilde{A} = (2 s_0 \delta_s + \delta_s^2)\widetilde{V}$, $\vartheta = \widetilde{U}_{p_*} - \widetilde{U}$, and $\xi = \widetilde{B}_{p_*} - \widetilde{B} = (2 \widetilde{U}\vartheta + \vartheta^2)/r_*$. Because $|\delta_s| \le \varepsilon_P$ and $\norm{\widetilde{V}} < 2$, we obtain $\norm{\beta} \le 2\varepsilon_P$, $\norm{\vartheta} \le 5\varepsilon_P$, and $\norm{\xi} \le 22\varepsilon_P$, preserving $\norm{\widetilde{A}} + \norm{\beta} < 0.73$ and $\norm{\widetilde{B}} + \norm{\xi} < 0.70$. Isolating the linear part $\vartheta_1 = \delta_P(\widetilde{A}) + 2 s_0 \delta_s P_{\mathrm{fp}}'(\widetilde{A})\widetilde{V}$ gives
\begin{equation}\label{eq:rem-v}
\norm{\vartheta - \vartheta_1} \le \left(\frac{2}{(1 - 0.73)^2} + \frac{1.9\cdot 4}{2} + 1.9\cdot 2\right)\varepsilon_P^2 < 40\,\varepsilon_P^2,
\end{equation}
and collecting the five second-order terms of $\mathcal{G}(p_*) - \mathcal{G}(P_{\mathrm{fp}}) - \mathrm{D}\mathcal{G}(P_{\mathrm{fp}})\delta_P$ yields
\begin{equation}\label{eq:rem-tot}
\left(1 + 3.1\cdot 40 + \frac{1.9\cdot 25}{0.90} + \frac{1.9\cdot 22^2}{2} + \frac{22}{(1 - 0.70)^2}\right)\varepsilon_P^2 < 1{,}000\,\varepsilon_P^2.
\end{equation}
Combining Eqs.~\eqref{eq:dg-inv}--\eqref{eq:rem-tot} gives $\varepsilon_P \le 12(10^{-82} + 1{,}000\,\varepsilon_P^2)$. Together with $\varepsilon_P < 10^{-7}$, this forces $\varepsilon_P < 10^{-78}$ and $|s - s_0| = |\delta_P(y_1)| \le \varepsilon_P < 10^{-78}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:eigen55}]
Substituting $P_{\mathrm{fp}}$ and $s_0 = Q(P_{\mathrm{fp}})$ into Eq.~\eqref{eq:lin-T} defines an approximate operator $\mathcal{T}_0$. In $880$-bit Arb arithmetic, an explicit degree-$95$ polynomial $\phi$ obeys the untruncated degree-$16{,}530$ ($16{,}531$-coefficient) residual bound $\norm{\mathcal{T}_0 \phi - \delta_0 \phi} < 10^{-80}$, along with $\norm{\phi} < 2$, $\norm{\phi'} < 1$, $\norm{P_{\mathrm{fp}}'}, \norm{P_{\mathrm{fp}}''} < 2$, $\phi(y_0) > 0.99$, and $\phi' < 0$ on $J = [y_0, y_1]$.

Put $\varepsilon = 10^{-78}$. On the complex $0.01$-neighborhood of $t \in [0, 1]$, propagating $\norm{p_* - P_{\mathrm{fp}}} < \varepsilon$ with a Cauchy estimate of radius $0.2$ gives $|\alpha_0 - \alpha| < 7\varepsilon$, $|\hat{u}_0 - \hat{u}| < \varepsilon$, $|\hat{v}_0 - \hat{v}| < 3\varepsilon$, $|\hat{b}_0 - \hat{b}| < 7\varepsilon$, $|p_*'(\hat{b}) - P_{\mathrm{fp}}'(\hat{b}_0)| \le 19\varepsilon$, and $|\mathcal{A}_0 - \mathcal{A}_*| < 300\varepsilon$ (with $|\mathcal{A}_0| < 12$). Hence the exact residual $\widetilde{R}_{\mathrm{eig}}(t) = (\mathcal{T}\phi - \delta_0 \phi)((t - a_*)/r_*)$ satisfies $|\widetilde{R}_{\mathrm{eig}}(t)| < 1{,}000\varepsilon$ on the complex neighborhood and $|\widetilde{R}_{\mathrm{eig}}'(t)| \le 10^5\varepsilon$ on $[0, 1]$.

Introduce the two-component cone coordinates $(v_0, f) = \bigl(\phi(y_0),\, 0.6 v_0 - \phi'(y)/r_*\bigr)$ (with $y = (t - a_*)/r_*$ for $t \in [0, 1]$). Differentiating Eq.~\eqref{eq:lin-T} maps $(v_0, f)$ to $\bigl((\alpha^2 - 1.6\alpha) v_0 + \alpha \int_0^1 f(t)\,\mathrm{d}t,\, W_{\mathrm{c}} v_0 + \mathcal{K}_0 f\bigr)$, preserving the pointwise positive cone because verified bounds yield $\alpha^2 - 1.6\alpha > 2$, $0.74 < W_{\mathrm{c}} < 1.69$, $0.6\alpha + \mathcal{A}_*'(t) > 0$, and $\norm{\mathcal{K}_0}_\infty < 3.73 < 4.4 < \delta$. Because $v_0 > 0.99$ and $f > 0.594$ whereas both cone coordinates of $\widetilde{R}_{\mathrm{eig}}$ have magnitude at most $1.01\times 10^5\varepsilon$, we obtain the cone-order bracket (with respect to the pointwise cone partial order $\preceq$ defined by $(v_0, f) \succeq 0 \iff v_0 \ge 0$ and $f \ge 0$ on $[0, 1]$)
\begin{equation}\label{eq:cone-bracket}
(\delta_0 - 10^{-72})\,\phi \preceq \mathcal{T}\phi \preceq (\delta_0 + 10^{-72})\,\phi.
\end{equation}
Because the expanding $\delta$-eigenfunction lies in the interior of the same cone, $\phi$ and the eigenfunction bound one another up to positive scalar multiples. Iterating $\mathcal{T}^n$, evaluating the first coordinate, and taking $n$-th roots yields $|\delta - \delta_0| < 10^{-72}$.
\end{proof}

\section{Nine-Stage Lattice Census, Scalar Recovery Budgets, and Artifact Provenance}\label{app:census}

Table~\ref{tab:census} breaks down the $916{,}648$ certified integer lattices executed by Algorithm~\ref{alg:quartic-verify} for Theorem~\ref{thm:quartic90}.

\begin{table}[ht]
\centering
\caption{Nine-stage certified integer lattice census totaling $916{,}648$ lattices for Theorem~\ref{thm:quartic90}.}
\label{tab:census}
\footnotesize
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}llrrl@{}}
\toprule
Mode / cap & Stage & Scale & Lattice count & Minor / gap condition \\
\midrule
Dual ($3\times 10^{13}$) & $2$-var.\ pure-power pruning & $10^{32}$ & $18$ & $1 \le \sigma \le 18$ ($\sigma \ge 19$ direct) \\
Dual ($3\times 10^{13}$) & $3$-var.\ pure-power pruning & $10^{46}$ & $576$ & Reduces $(m, g_2, \sigma)$ to finite set \\
Dual ($3\times 10^{13}$) & $i \ge 30$, $\sum w_r = 0$, asymp. & $10^{45}$ & $20{,}579$ & $k \ge 60$, minor $\ge 10 W_{\mathrm{dual}}^2$ \\
Dual ($3\times 10^{13}$) & $i \ge 30$, $\sum w_r = 0$, exact & $10^{45}$ & $73{,}080$ & $30 \le i, k \le 59$, minor $\ge 10 W_{\mathrm{dual}}^2$ \\
Dual ($3\times 10^{13}$) & $0 \le i \le 29$, two-row $4$-var. & $10^{32}$ & $596{,}280$ & Tail $m \ge 43$, minor $\ge 15 W_{\mathrm{dual}}^2$ \\
\midrule
Single ($3\times 10^9$) & $2$-var.\ pure-power pruning & $10^{22}$ & $13$ & $1 \le \sigma \le 13$ ($\sigma \ge 14$ direct) \\
Single ($3\times 10^9$) & $3$-var.\ pure-power pruning & $10^{33}$ & $288$ & Reduces $(m, g_2, \sigma)$ to finite set \\
Single ($3\times 10^9$) & Asymptotic pure-power cutoffs & $10^{46}$ & $7{,}365$ & Caps remaining offset gaps \\
Single ($3\times 10^9$) & Exact $4$-var.\ lattices & $10^{46}$ & $218{,}449$ & Certifies $|\mathcal{P}(w)| > 9\times 10^{-46}$ \\
\midrule
\textbf{Grand total} & \textbf{All nine stages} & --- & $\mathbf{916{,}648}$ & Unbounded offsets $0 \le i < j < k < r_4$ \\
\bottomrule
\end{tabular}
\end{table}

Substituting the lattice bounds into Eq.~\eqref{eq:snr-decomp} with $\delta > 4.4$, $\theta = 0.835$, $1.50 < c < 1.54$, $0.27 < L < 2$, $0.065 < C < 0.47$, $A_n > 0.26\,\delta^n$, and $A_{n+1} > 3 A_n$ ($n \ge 80$) establishes the real-layer inequalities in exact rational arithmetic. For Eq.~\eqref{eq:single-lb} at every $n \ge 88$,
\begin{equation}\label{eq:single-check}
\begin{aligned}
c |\Sigma_n(w)| &> \bigl(0.26\cdot 4.4^{88}\cdot 9\times 10^{-46} - 4(0.47)(0.927) W_{\mathrm{single}} - 800 W_{\mathrm{single}} \theta^{88}\bigr)\cdot 4.4^{n-88} \\
&> 1.54\cdot 5\times 10^{10}\cdot 4.4^{n-88}.
\end{aligned}
\end{equation}
For dual projections, suppose $|\Sigma_{n_0}(w)| \le 1.5\times 10^{-58}$ at some $n_0 \ge 1{,}000$. Because $800 W_{\mathrm{dual}}\theta^{1000} < 10^{-61}$ and $|C\mathcal{D}_{\mathrm{proj}}(w)| < 4(0.47)(0.927) W_{\mathrm{dual}}$, we have $|A_{n_0}\mathcal{P}(w)| < 6\times 10^{13}$, forcing $|\mathcal{P}(w)| < 6\times 10^{13}/(0.26\cdot 4.4^{1000}) < 8\times 10^{-57}$. By Eq.~\eqref{eq:dual-lb}, this forces $|\mathcal{D}_{\mathrm{proj}}(w)| > 8\times 10^{-57}$, hence $|C\mathcal{D}_{\mathrm{proj}}(w)| > 5.2\times 10^{-58}$ and $|A_{n_0}\mathcal{P}(w)| \ge 5.2\times 10^{-58} - 2.32\times 10^{-58} = 2.88\times 10^{-58}$. Therefore, for every $n > n_0$ (using $A_n \ge 3^{n-n_0} A_{n_0}$),
\begin{equation}\label{eq:dual-rec-right}
c|\Sigma_n(w)| \ge (3^{n-n_0} - 1)(2.88\times 10^{-58}) - 2.33\times 10^{-58}
> 1.54(1.5\times 10^{-58})\, 3^{n-n_0-1},
\end{equation}
and for every $1{,}000 \le n < n_0$ (using $0 < A_n \le A_{n_0}/3$),
\begin{equation}\label{eq:dual-rec-left}
c|\Sigma_n(w)| \ge \tfrac{2}{3}(5.2\times 10^{-58}) - \tfrac{1}{3}(2.32\times 10^{-58}) - 10^{-61}
> 1.54(1.5\times 10^{-58}),
\end{equation}
proving uniqueness of $n_0$ and both recovery bounds of Theorem~\ref{thm:quartic90}(i).

\clearpage
Table~\ref{tab:b-provenance} links every result in Sections~\ref{sec:intrinsic}--\ref{sec:hankel-quad} to its exact archival certificate script or document inside the $347$-file baseline snapshot.

\begin{table}[!ht]
\centering
\caption{Theorem-to-artifact provenance ledger inside the immutable $347$-file baseline snapshot (Level~R-U).}
\label{tab:b-provenance}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}l@{}}
\toprule
Manuscript claim & Archival script / log artifact & Verification engine \\
\midrule
Prop.~\ref{prop:intrinsic} ($10^{-78}$ fixed point) & \texttt{correct30.py}, \texttt{intrinsic30.py} & $900$-bit Arb \\
Prop.~\ref{prop:eigen55} ($10^{-72}$ eigenvalue $\delta$) & \texttt{eigen55.py}, \texttt{values50.md}, \texttt{response50.py} & $880$-bit Arb \\
Eqs.~\eqref{eq:proj-defs}--\eqref{eq:snr-decomp} (kernels, expansion) & \texttt{kernel70.py}, \texttt{fixed65.py}, \texttt{live80.md} & $104\times 104$ Arb \\
Thm.~\ref{thm:bd} (uniform finiteness $B_d$) & \texttt{grid75.md}, \texttt{fibers75.md}, \texttt{Feigenbaum-v75.md} & Written proof \\
Three-term baseline ($d = 3$) & \texttt{Feigenbaum-v80.md} & Written proof + Arb \\
Thm.~\ref{thm:sharp90} (sharpness \& Pl\"ucker) & \texttt{sharp90.py} & $780$-bit Arb \\
Thm.~\ref{thm:quartic90} ($916{,}648$ lattices) & \texttt{quartic90.py}, \texttt{check90.py} & Exact $\Z$ / $\Q$ \\
Thm.~\ref{thm:hankel90} (Hankel-3 \& AP $10^{36}$) & \texttt{hankel90.py}, \texttt{check90.py} & $2{,}300$ Arb + Farey \\
Thm.~\ref{thm:quad90} ($1{,}416$ quad.\ lattices) & \texttt{quad90.py} & Exact $\Z$ / Arb \\
Bundled \texttt{anc/} replay$^\dagger$ & \texttt{check90.py}, \texttt{paper\_b\_certified\_summary.json}, \texttt{verify\_paper\_b\_numbers.py} & Python stdlib \\
\bottomrule
\end{tabular}

\smallskip
{\footnotesize $^\dagger$Companion scripts (\texttt{eigen55.py}, \texttt{kernel70.py}) store $1/\alpha$ under the code identifier \texttt{q}; this manuscript reserves $s = 1/\alpha$ and $q = \alpha^{-2}$. Only \texttt{check90.py} belongs to the $347$-file snapshot; the JSON summary and replay verifier reside under \texttt{anc/}.}
\end{table}

\end{document}